\documentclass[11pt,a4paper]{article}
\usepackage[margin=24mm,top=24mm,bottom=24mm,headheight=23pt,headsep=14pt,footskip=29pt]{geometry}
\usepackage{amsmath,amssymb,mathtools,lmodern,booktabs,xcolor,ragged2e,tikz,fancyhdr}
\usepackage[unicode,colorlinks=true]{hyperref}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\definecolor{ink}{HTML}{182C3B}
\definecolor{accent}{HTML}{006B66}
\definecolor{mute}{HTML}{4B6473}
\definecolor{hair}{HTML}{C0D4D5}
\definecolor{orange}{HTML}{A84C22}
\definecolor{pale}{HTML}{EFF7F5}
\hypersetup{linkcolor=accent,urlcolor=accent,citecolor=accent,pdfauthor={Viktor Diakin}}
\hypersetup{pdftitle={How Many Scores Detect a Difference Under Shared Observer Selection?}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}

\newcommand{\rt}{\operatorname{spr}}
\newcommand{\rk}{\operatorname{rank}}

\newcommand{\eq}{\kappa}
\newcommand{\sep}{\kappa_{\rm sep}}
\newcommand{\Hh}{\mathcal H}
\newcommand{\DOI}[1]{\href{https://doi.org/#1}{\textsf{doi #1}}}
\newcommand{\ARX}[1]{\href{https://arxiv.org/abs/#1}{\textsf{arXiv #1}}}
\newcommand{\tagline}[1]{\par{\sffamily\bfseries\color{accent}\fontsize{9.5}{12}\selectfont #1\par}\vspace{2pt}}
\newcommand{\lead}[1]{{\sffamily\bfseries\color{accent}#1}\enspace}
\newcommand{\sub}[1]{\par\addvspace{6pt}{\sffamily\bfseries\color{ink}\fontsize{13}{16}\selectfont #1\par}\nopagebreak}
\newcommand{\pstart}[2]{\clearpage\pdfbookmark[1]{#2}{pg#1}{\sffamily\bfseries\fontsize{18.5}{22}\selectfont{\color{accent}#1}\hspace{10pt}#2\par}\vspace{4pt}}
\newcommand{\ed}{\unskip\nobreak\hfill\(\square\)\par}
\newcommand{\note}[1]{\par\addvspace{4pt}\begingroup\setlength{\fboxsep}{9pt}\noindent\colorbox{pale}{\parbox{\dimexpr\linewidth-2\fboxsep\relax}{\RaggedRight\color{ink}#1}}\par\endgroup}
\newcommand{\captn}[1]{\par{\sffamily\small\color{mute}#1\par}}
\newcommand{\tech}{\fontsize{10.7}{14.25}\selectfont\setlength{\parskip}{5.3pt}}
\newcommand{\base}{\fontsize{11.15}{15.1}\selectfont\setlength{\parskip}{6.1pt}}
\renewcommand{\headrule}{\hbox to\headwidth{\color{hair}\leaders\hrule height .55pt\hfill}}
\begin{document}
\color{ink}\RaggedRight\base
\pdfbookmark[1]{Abstract}{pg0}
\tagline{MATHEMATICAL STATISTICS \enspace / \enspace LINEAR ALGEBRA}
{\sffamily\bfseries
\fontsize{25}{29.5}\selectfont How many scores detect a difference\\under shared observer selection?
\par}
{\sffamily\large Viktor Diakin}\quad{\small\color{mute}Independent researcher \enspace / \enspace \href{https://orcid.org/0009-0005-9821-6604}{ORCID 0009-0005-9821-6604}}
\par\vspace{4pt}
\sub{Why do we find ourselves in this epoch?}
\par Imagine two histories that differ in how many people witness a technological transition. Drawing a birth and drawing a year of conscious life need not give the same odds. We ask which predictions remain distinguishable when both histories use one unknown sampling rule. The model does not explain why a particular person is alive today.
\sub{Abstract}
\par For three epochs and three observer types, any single score can be matched with weight ratio below $1.01$, yet matching all frequencies requires ratio 10. The difference at equal weights is only $4.6875\cdot10^{-8}$ in total variation.
\par For $m$ epochs and $n$ types the worst equality cost is $\min(m-1,n-1)$ if agreement is possible and $\min(m-1,n)$ otherwise. We also determine the maximal algebraic degree of a finite threshold for rational tables.
\par For bounded scores, retaining a fraction of a guaranteed positive minimum has a dimension-independent bound at fixed weight budget and minimum. Retaining half the actual distance can require exponentially many scores even with both fixed. With no common lower bound across tables and $n\ge m-1$, the worst cost for half is $2^{(0.18872\ldots+o(1))m}$ at any fixed budget above one.
\sub{Why separate scores can mislead}

\par Each score may need a different profile. Even the best single score chosen after seeing both tables can miss the discrepancy.
\[
 \underbrace{\ \forall \ell\ \exists w_\ell\quad \ell^\top \Delta(w_\ell)=0\ }_{\rt(w_\ell)<1.01}
 \qquad\nRightarrow\qquad
 \underbrace{\ \exists w\quad\Delta(w)=0\ }_{\rt(w)<10}.
\]
\captn{Here $\Delta$ is the difference of the two normalized distributions. Section 2 gives the numerical example. Sections 3--5 prove the sharp dimension bounds.}
\pstart{1}{The comparison and exact equality}
\tech
\par Let $A,B\in\R_{>0}^{m\times n}$, $m,n\ge2$. Column $j$ counts observer opportunities of type $j$ across the $m$ epochs. A rule chooses a cell with probability proportional to its count times the type weight $w_j>0$. Only the epoch is reported. Write
\[
 P_A(w)=\frac{Aw}{\one^\top Aw},\quad
 P_B(w)=\frac{Bw}{\one^\top Bw},\quad
 \Delta(w)=P_A(w)-P_B(w)\in\Hh=\ker\one^\top .
\]
\par A score is the expectation of a fixed function of the reported epoch. A list of scores is a linear map $L$ on $\Hh$, extended arbitrarily to $\R^m$. Define
\[
 \rt(w)=\frac{\max_j w_j}{\min_j w_j},\qquad
 \eq_L=\inf_{w>0\,:\,L\Delta(w)=0}\rt(w),\qquad \eq=\eq_I .
\]
\par We use $\inf\varnothing=\infty$. A finite infimum is attained by compactness after setting $\min w=1$. Let $s(A,B)$ be the least number of scores for which $L\Delta(w)=0$ implies $\Delta(w)=0$ for every $w>0$. Scores may use $A,B$ and must be fixed before $w$ is specified. We allow zero scores.
\par \lead{Theorem 1.}Over strictly positive tables of the indicated size,
\[
 \max_{\eq<\infty}s(A,B)=\min(m-1,n-1),\qquad
 \max_{\eq=\infty}s(A,B)=\min(m-1,n).
\]
\par More strongly, in the first case prescribe any rational $K>1$ and in the second put $K=\infty$. For every $\varepsilon>0$ there are positive integer tables with $\eq=K$ for which every $L$ of rank below the corresponding bound admits $w>0$ with $\rt(w)<1+\varepsilon$, $L\Delta(w)=0$ and $\Delta(w)\ne0$. Thus $\eq_L<1+\varepsilon$.
\par \lead{Theorem 2.}Over positive rational tables, the maximum algebraic degree over $\Q$ of a finite $\eq$ is
\[
 \boxed{\quad D(m,n)=\max\{\min(m,n),\ 2\min(m,n-1)-2\}.\quad}
\]
\par Both terms are attainable in the ranges where they determine the maximum. Integer data suffice. The witnesses for the two theorems may differ.
\sub{What equality means}
\par Equality is pointwise in the common rule. If the two rules are fitted separately the answer can change, as Section 6 shows. A scalar score retains only its expectation. Observing the full law of an injective scalar encoding would retain all epochs. A single observed date does not reveal either law.
\note{\lead{Example}With three epochs and two types the worst case requires one score if agreement is possible, but two otherwise. With three epochs and four types the maximal degree is four. Sections 8--11 prove the degree formula.}
\pstart{2}{Three epochs and a tenfold threshold}
\base
\par Put $s=w_1+w_2+w_3$, $t=(w_3-(w_1+w_2)/2)/s$ and $y=(w_2-w_1)/s$. With $u=\one/3$, $h_i=e_i-e_3$, $\rho=1/16$ and $\eta=10^{-6}$, specify the tables by
\[
 \begin{aligned}
 Aw/s &=u-\rho y h_1,\\
 Bw/s &=(1+t)u-\rho\big[(y+\eta(t-3/4))h_1+yh_2\big].
 \end{aligned}
\]
\par Both right sides become linear in $w$ after multiplication by $s$. They have positive entries on every coordinate vector because $1+t\ge1/2$, $|y|\le1$ and $\rho(2+2\eta)<1/6$. Clearing denominators gives integer tables. Hence
\[
 (1+t)\Delta/\rho=\big[\eta(t-3/4)-ty\big]h_1+yh_2 .
\]
\par Equality forces $y=0$ and $t=3/4$, so precisely the multiples of $(1,1,10)$ work.
\sub{Matching any one score}
\par Let the score have coefficients $a,b$ on $h_1,h_2$. If $a=0$, use uniform weights. Otherwise one of the choices $t=\pm10^{-3}$ has $|b-at|\ge10^{-3}|a|$. Set
\[
 y=\frac{a\eta(3/4-t)}{b-at},\qquad
 w=(1-t-3y/2,\ 1-t+3y/2,\ 1+2t).
\]
\par This gives equality of the two means. Since $|y|\le0.000751$, all weights lie in $(0.997,1.003)$, so their ratio is strictly below $1.01$.
\begin{center}
\begin{tikzpicture}[x=1.88cm,y=1.26cm,font=\sffamily\small]
\draw[hair,->](-1.9,0)--(1.75,0) node[right,ink]{$X$};
\draw[hair,->](0,-1.16)--(0,1.26) node[above,ink]{$Y$};
\draw[accent,very thick](-1.799,1.05)--(.301,-1.05);
\draw[orange,very thick](-1.801,-1.05)--(.299,1.05);
\draw[mute,dashed,thick](-1.8,-.81)--(1.7,.765);
\fill[ink] (0,0) circle (1.7pt) node[below right]{$0$};
\fill[accent] (-.51655,-.23245) circle (2pt);
\fill[orange] (-1.36545,-.61445) circle (2pt);
\draw[accent,very thick](2.25,.62)--(2.7,.62) node[right,ink]{$t=+0.001$};
\draw[orange,very thick](2.25,0)--(2.7,0) node[right,ink]{$t=-0.001$};
\draw[mute,dashed,thick](2.25,-.62)--(2.7,-.62) node[right,ink]{One score matches};
\end{tikzpicture}
\end{center}
\captn{Figure 1. In coordinates $X=(t-3/4)-ty/\eta$ and $Y=10^3 y$, two fixed choices of $t$ give the solid lines. The dashed line $Y=0.45X$ represents equality of one score. Both intersections miss the origin, which represents agreement of both scores.}

\sub{How close can the two laws get?}
\par In any dimension write $V(w)=\tfrac12\|\Delta(w)\|_1$ for total variation distance. For $G\ge1$, Corollary 4.1 gives
\[
  \min_{\rt(w)\le G} V(w)=\frac{\rho\eta\,\max\{10-G,0\}}{4(2G+1)} .
\]
\par The profile $(1,1,\min\{G,10\})$ attains the bound. With equal weights the second share already agrees. The first and third each differ by just $\delta=3\rho\eta/4=4.6875\cdot10^{-8}$. Section 13 gives a test bound.

\pstart{3}{Compressing the comparison}
\base
\par We need a fixed linear map that works at every finite value of a real parameter. We give an elementary version of a row reduction suggested by the singular blocks of the Kronecker form [5].
\par \lead{Lemma 3.1.}If $M(t)=M_0+tM_1$ has rank $r$ over $\R(t)$, there is a constant matrix $C$ with $r$ rows such that $\ker CM(t)=\ker M(t)$ for all real $t$.
\par \lead{Proof.}When there are more than $r$ rows, clear denominators in a left dependence and choose a nonzero polynomial row $p(t)=\sum_{j=0}^k t^j p_j$ of least degree satisfying $pM=0$. Define its tails $p^{[i]}=\sum_{j=i}^k t^{j-i}p_j$. For $i>0$ the product $p^{[i]}M$ is constant, by coefficient comparison.
\par The row $p_0$ lies outside the span of $p_1,\ldots,p_k$. Otherwise subtract a linear combination of the tails with $i>0$ from $p$ to obtain a row $q$ of degree $k$ with $q(0)=0$. Then $qM$ is constant and vanishes at zero. Dividing $q$ by $t$ contradicts minimality. For $k=0$ the claim is immediate.
\par Take a constant row basis containing $p_0$ with the remaining rows spanning a complement containing $p_1,\ldots,p_k$. Delete the row corresponding to $p_0$. The identity $pM=0$ recovers this row at every $t$, including rank drops. Repeat until $r$ rows remain.\ed
\sub{Proof of the upper bounds in Theorem 1}
\par Set $M(t)=A-tB$ and $\lambda(w)=\one^\top Aw/\one^\top Bw$. The difference $\Delta(w)$ is a positive multiple of $M(\lambda(w))w$. The lemma gives at most $n$ scores, and the space $\Hh$ itself needs only $m-1$.
\par If $\Delta(w_*)=0$, put $v=P_B(w_*)$ and $P=I-v\one^\top$. Then $P$ fixes $\Hh$, while $PM(t)w_*=0$ identically since $Aw_*$ and $Bw_*$ both lie on the line through $v$. The pencil $PM(t)$ has rank at most $n-1$ over $\R(t)$. Apply the lemma to this pencil and restrict its row map to $\Hh$.\ed

\sub{How to report the reduced information}
\par Any $k$ scores can be implemented by the law of a randomized report with $k+1$ possible labels. Add a small positive multiple of each score row to $\one^\top/(k+1)$ for the first $k$ rows. Use the uniform row minus the sum of the perturbations for the last row. This gives a positive column-stochastic matrix with the same kernel on $\Hh$. Conversely, the first $k$ output frequencies determine the last.
\par In particular, when $n\ge m$ and agreement is possible, some pairs defeat every report with at most $m-1$ labels, even if its probabilities depend on the two tables. This includes every proper partition of the epochs.
\pstart{4}{Every smaller list can fail}
\tech
\par Fix a rational $K>1$ and put $d=\min(m-1,n-1)$. First take $m=n=d+1$, $d\ge2$. The aim is to meet every line in $\Hh$ near uniform weights while reaching the origin only at spread $K$. Write $u=\one/(d+1)$, $h_i=e_i-e_{d+1}$ and
\[
 \begin{gathered}
 s=\one^\top w,\qquad \bar w=d^{-1}\textstyle\sum_{j=1}^d w_j,\qquad
 t=(w_{d+1}-\bar w)/s,\qquad t_*=(K-1)/(K+d),\\
 y_i=(w_{i+1}-w_1)/s \quad (1\le i<d).
 \end{gathered}
\]
\par On $s=1$ the coordinates $(t,y)$ determine $w$ affinely. Indeed $\bar w=(1-t)/(d+1)$, $w_{d+1}=\bar w+t$, and $w_1=\bar w-\sum_i y_i/d$. The uniform point is $(0,0)$. Choose small rational $\eta,\rho>0$ and define
\[
 \begin{aligned}
 Aw/s &= u-\rho\sum_{i<d} y_i h_i,\\
 Bw/s &= (1+t)u-\rho\left[\eta(t-t_*)h_1+\sum_{i<d} y_i(h_i+h_{i+1})\right].
 \end{aligned}
\]
\par Positivity follows by testing the finitely many columns and using $1+t\ge1-1/d$. In $h$-coordinates, with $e_i$ now denoting unit vectors of $\R^d$, we have
\[
 F(t,y)=\frac{1+t}{\rho}\Delta(w)
 =\eta(t-t_*)e_1+\sum_{i<d}y_i(e_{i+1}-te_i).
\]
\par The last $d-1$ components force $y=0$ at equality. Thus $t=t_*$ and $w$ is proportional to $(1,\ldots,1,K)$.
\par \lead{Uniformity over scores.}Choose $d$ distinct rational $t_j$ close enough to zero, avoiding $t_*$, so that small $y$ give spread below $1+\varepsilon$ for all of them. The last $d-1$ vectors in $F$ span the kernel of $v(t)=(1,t,\ldots,t^{d-1})$. For every unit vector $z$, at least one $j$ has $|v(t_j)z|\ge c>0$, uniformly by Vandermonde invertibility. Take
\[
 \alpha=\eta(t_j-t_*)/(v(t_j)z).
\]
\par The unique solution of $F(t_j,y)=\alpha z$ satisfies $\|y\|\le C\eta$ since only finitely many basis inverses occur. One small $\eta$ works for all $z$. Choose $z$ in the kernel of any rank-deficient list. For $d=1$ use $Bw=su$, $Aw=su+\rho(w_2-Kw_1)h_1$ with small positive $\rho$.
\par \lead{Enlargement.}Split a row into positive proportional parts in both tables. This injects the old difference space into the new one. Split a column in common proportions to replace its weight by a convex average, and lift old weights by copying. Both operations preserve the full threshold and the lower bound. Clear denominators.\ed

\par \lead{Corollary 4.1.}For the square construction with $d\ge2$ and $1\le G\le K$, write $\tau=(G-1)/(G+d)$. Then
\[
 \min_{\rt(w)\le G} V(w)=\rho\eta\,(t_*-\tau)/(1+\tau).
\]
\par Indeed $w_{d+1}/\bar w\le G$ gives $t\le\tau$. For $a=(v(t),0)$ we have $|a\Delta|=\rho\eta(t_*-t)/(1+t)\le(\max a-\min a)V$ by splitting $\Delta$ into positive and negative parts. The range is $1$ for $t\ge0$, and $1-t$ for $t<0$. In the latter case $(t_*-t)/(1-t^2)\ge t_*$. The minimum follows, with equality at $(1,\ldots,1,G)$. For $G>K$ it is zero.\ed
\pstart{5}{When agreement is impossible}
\tech
\par Let $d=\min(m-1,n)$. Start with $d+1$ rows and $d$ columns. Let $V_j$ be the space of polynomials of degree at most $j$. Write $\mu f=\frac12\int_{-1}^1 f(x)\,dx$.
\par \lead{Lemma 5.1.}If $0\ne g\in V_d$ and $\mu g=0$, then some sign-changing root $t$ in $(-1,1)$ satisfies $\mu(g/(x-t))\ne0$. For coefficient norm $\|g\|=1$ one may require $|\mu(g/(x-t))|\ge b_d>0$ with $b_d$ independent of $g$.
\par \lead{Proof.}Form $R(x)=\prod_t(x-t)$ over the distinct sign-changing roots in the open interval. There is at least one. The polynomial $g/R$ has constant weak sign and nonzero integral. Partial fractions give
\[
   \mu(g/R)=\sum_t \frac{1}{R'(t)}\,\mu\!\left(\frac{g}{x-t}\right).
\]
\par A nonzero summand persists locally in the following sense. Bracket its root tightly by points of opposite sign. Every sufficiently close polynomial changes sign within the bracket. The mean of $(g(x)-g(t))/(x-t)$ varies continuously in coefficients and $t$, even at multiple roots. Shrink the bracket and the neighborhood to keep the absolute mean bounded below there. A finite subcover of the mean-zero unit sphere proves uniformity.\ed
\sub{A positive realization of every line}
\par The normalized quotients $f=(g/(x-t))/\mu(g/(x-t))$ so obtained form a bounded subset of $\{f\in V_{d-1}:\mu f=1\}$, by boundedness of division at a root in $[-1,1]$. Choose a rational simplex with $d$ vertices $f_i$ in that hyperplane, centered at $1$. Dilate it about $1$ until every quotient has positive barycentric coordinates of spread below $1+\varepsilon$. Indeed those coordinates converge uniformly to $1/d$ on bounded sets.
\par Choose an integer $c$ with $\mu((x+c)f_i)>0$ for all $i$. There is a rational isomorphism $T:V_d\to\R^{d+1}$ with $\one^\top T=\mu$ sending every $f_i,(x+c)f_i$ to strictly positive vectors. For instance, average $\mu$ equally across the rows, then add a small multiple of the nonconstant coefficient vector embedded isomorphically in $\Hh$. Set
\[
 A_i=T((x+c)f_i),\qquad B_i=T(f_i).
\]
\par For $f=\sum_i w_if_i$ with $w_i>0$ and $\sum_i w_i=1$, the difference is proportional to $T((x-\mu(xf))f)$, never zero. Each line spanned by $Tg$ is met using the quotient above since $\mu(xf)=t$. Apply the enlargement in Section 4. For $d=1$ the simplex is a point. This proves Theorem 1.\ed
\sub{A two-type illustration}
\par For $d=2$ use $f_1=1+400x$, $f_2=1-400x$. Write the mixture as $f=1+ux$. Before applying $T$, the relevant direction is
\[
  (x-u/3)(1+ux)=(1-u^2/3)x+u(x^2-1/3).
\]
\par As $u$ runs from $-\sqrt3$ to $\sqrt3$, the slope $u/(1-u^2/3)$ covers all real values, with the vertical direction at the endpoints. The spread never exceeds $(400+\sqrt3)/(400-\sqrt3)<1.01$.
\pstart{6}{Fitting the weights separately}
\base
\par A different experiment allows each history its own profile. Let $\sep$ be the infimum of $\max(\rt(u),\rt(v))$ over $P_A(u)=P_B(v)$, with positive $u,v$. Define $\kappa_{{\rm sep},\ell}$ using equality only of the mean score $\ell$.
\par \lead{Proposition 6.1.}We have $\sup_\ell\kappa_{{\rm sep},\ell}=\sep\le\eq$. For rational tables every finite $\sep$ has algebraic degree at most two, and two is attainable.
\par \lead{Proof.}At fixed budget $G\ge1$, the set of laws $P_A([1,G]^n)$ is compact and convex. A line segment in the box maps onto the segment joining the images of its endpoints, since the normalizing denominators are positive. The analogous statement holds for $B$. For $G<\sep$ the disjoint sets admit a strictly separating score. Taking the supremum gives the equality, including at infinity. At $\sep=1$ the result is immediate. Using one profile in both positions proves the inequality.
\par Rescale the profiles so that $Au=Bv$. Feasibility at $G$ is equivalent to
\[
 Au=Bv,\quad a+b=1,\quad a,b\ge0,\quad
 a\le u_j\le Ga,\quad b\le v_j\le Gb .
\]
\par Positivity of the tables rules out $a=0$ or $b=0$. The feasible polytope is compact. At its first feasible $G>1$ take a vertex and a nonsingular square subsystem of active equations. Only the two columns for $a,b$ involve $G$, so all minors of the augmented system have degree at most two. If every nonidentically zero minor stayed nonzero at that point, Cramer's rule would preserve the residual signs locally, giving a feasible point for smaller $G$. Thus the threshold is a root of a nonzero polynomial of degree at most two.\ed
\sub{A strict gap with two types}
\[
 A=\begin{pmatrix}1&3\\2&1\end{pmatrix},\qquad
 B=\begin{pmatrix}1&2\\2&1\end{pmatrix}.
\]
\par With shared weights, the first-to-second odds for $A$ always exceed those for $B$, hence $\eq=\infty$. With separate weights the lowest odds for $A$ and highest for $B$ first meet when
\[
 \frac{G+3}{2G+1}=\frac{1+2G}{2+G},
 \qquad 3G^2-G-5=0,\qquad \sep=\frac{1+\sqrt{61}}6 .
\]
\captn{The separating score above may depend on the budget. The proposition concerns a supremum of thresholds, with no assertion of a single optimal score at all budgets.}

\pstart{7}{Ordered birth cohorts}
\tech
\par What changes if the columns really are ages? Take consecutive dates $i=0,\ldots,m-1$ and ages $j=0,\ldots,n-1$. Let $b_k>0$ be births in one history and $b_k r_k$ in the other, where $r_k>0$ is strictly increasing on the required dates. Both histories use the same positive survival sequence $l_j$. Put
\[
 A_{ij}=l_j b_{i-j}r_{i-j},\qquad B_{ij}=l_j b_{i-j},\qquad
 G_0=\min_{1\le j\le n-2}\frac{l_j}{\sqrt{l_{j-1}l_{j+1}}} .
\]
\par Assume $l$ is log-concave and take the empty minimum as infinity.
\par \lead{Proposition 7.1.}For $\rt(w)\le G_0$, the ratios $(Aw)_i/(Bw)_i$ strictly increase, so the mean date under $P_A$ exceeds that under $P_B$. For every $G>G_0$ and every strictly increasing positive $r$ on the two-date model, some positive birth sequence and some profile of spread $G$ make both date laws identical.
\par \lead{Proof.}Extend $h_j=l_jw_j$ by zero outside the age range. At the stated budget $h_j^2\ge h_{j-1}h_{j+1}$. Thus $h_{a+1}/h_a$ decreases weakly within the support, the elementary order-two total positivity criterion [8]. For $k<q$ the minors
\[
 D_{kq}=h_{i-k}h_{i+1-q}-h_{i-q}h_{i+1-k}
\]
\par are nonnegative, including at the support boundaries. The cross product for adjacent dates is
\[
 (Aw)_{i+1}(Bw)_i-(Aw)_i(Bw)_{i+1}
   =\sum_{k<q} b_k b_q(r_q-r_k)D_{kq}>0 ,
\]
\par because $k=i-n+1$, $q=i+1$ give a strictly positive term. The difference in mean dates is the covariance under $P_B$ of the date and $P_A/P_B$, positive by strict increase.
\par Above the boundary, at a minimizing $j$ set $w_j=1$, $w_{j-1}=w_{j+1}=G$ and other weights to one. For $i=0$ the pair $(-j,1-j)$ gives $h_j^2-h_{j-1}h_{j+1}<0$. Concentrating births on this pair, with a small positive background, makes the cross product negative. Concentrating instead on the two outermost birth dates makes it positive. Interpolate between these positive sequences. At zero cross product the two-date laws agree.\ed
\note{For $l=(1,3/4,1/4)$ the boundary is $3/2$. Sharpness is uniform over histories. It gives no claim of a collision above $3/2$ for a particular fixed pair.}
\par For a concrete reversal take $w=(2,1,2)$, $r=(1,2,3,4)$ and $b=(a,1,1,a)$ in birth-date order. The cross product is $3a^2+8a-7/16$. Its positive root gives exact agreement, with every birth intensity positive.
\pstart{8}{The algebraic degree of the threshold}
\base
\par A rational table can have an irrational optimal spread. Its degree means the degree of its minimal polynomial over $\Q$. We first bound this degree without genericity assumptions. For fixed $t$, equality reduces to the parametric linear program
\[
  \min_{w,G}\, G \qquad M(t)w=0,\quad 1\le w_j\le G,
  \qquad M(t)=A-tB . \tag{1}
\]
\par We use the rational dependence of a basis on a scalar parameter [6], keeping track of the degrees that occur at the first contact with equality.
\par \lead{Proof of the upper bound in Theorem 2.}Let $r=\rk_{\Q(t)}M(t)$. Take a finite optimum $G_*>1$ at $t_*$. The value one is rational. At fixed $t_*$ choose a vertex of the optimal face in (1). At least one coordinate equals 1 by scaling, and at least one equals $G_*$ by optimality. Partition the coordinates into lower, upper and interior sets $L,U,F$.
\par With $c_i$ the columns of $M(t)$ and $c_S=\sum_{i\in S}c_i$, put $k=|F|+1$. The system
\[
 [\,M_F(t)\ \ c_U(t)\,]\binom{w_F}{G}=-c_L(t) \tag{2}
\]
\par has column rank $k$ at $t_*$. Otherwise a small two-sided perturbation preserves feasibility and all active constraints, contradicting extremality. Hence $k\le\min(r,n-1)$. Choose $k$ independent rows there. Locally they give rational functions with a common denominator of degree at most $k$ and numerators of degree at most $k$.
\par \lead{Case 1.}If another row gives a nonzero residual polynomial after clearing denominators, $t_*$ is a root of a $(k+1)$-minor of the augmented system. The minor has degree at most $k+1\le r$, since its columns are linear combinations of those of $M$. Consequently $G_*\in\Q(t_*)$ has degree at most $r$.
\par \lead{Case 2.}Otherwise (2) holds throughout a neighborhood. The interior coordinates remain strictly interior. Therefore $G(t)=p(t)/q(t)$ has a local minimum. Either it is constant and rational or
\[
 0=(p'q-pq')(t_*),\qquad \deg(p'q-pq')\le 2k-2 .
\]
\par The possible term of degree $2k-1$ cancels. Since $r\le\min(m,n)$, the two cases give the claimed bound. The same vertex argument shows that at most $m-1$ weights strictly between the two extremes are needed.\ed

\pstart{9}{Rational functions of maximal degree}
\base
\par To attain the stationary bound we need a critical \emph{value} whose degree is as large as that of the critical point. The following construction separates this arithmetic question from the positivity of the tables.
\par \lead{Lemma 9.1.}For each $r\ge2$, a dense set in real coefficient space consists of rational pairs $(p,q)$ of degree at most $r$ for which $W=p'q-pq'$ is irreducible of degree $2r-2$ over $\Q$, and at every root $\alpha$ of $W$, $p(\alpha)/q(\alpha)$ is defined and has degree $2r-2$.
\par \lead{Proof.}First treat all coefficients as algebraically independent. Full degree, separability of $W$ and absence of common roots with $q$ hold generically. For full degree and separability use the explicit Eisenstein pairs below. For coprimality use $W\equiv-pq'\pmod q$ with generic $p,q$. Equivalently, one can test the resultants for nonvanishing.
\par Distinct critical roots have distinct values generically. Indeed, extend formal differentiation in the coefficients $p_0,p_1$ to the splitting field, which is possible by separability in characteristic zero. In differentiating at a critical root the term involving the derivative of the root vanishes. Thus, writing $f=p/q$,
\[
 \partial_{p_0} f(\alpha)=\frac{1}{q(\alpha)},\qquad
 \partial_{p_1} f(\alpha)=\frac{\alpha}{q(\alpha)} .
\]
\par Equality of two values would force equality of both derivatives and then of the roots. Distinctness therefore holds off a proper algebraic set, by taking the discriminant in $z$ of $\operatorname{Res}_t(W,p-zq)$ and requiring its full degree in $z$.
\par For $r\ge3$, choose a prime $l\mid(r-1)$ and start with
\[
 p=t^r+1,\qquad q=t^{r-1}+lt .
\]
\par Then $W\equiv t^{2r-2}\pmod l$ and $W(0)=-l$. For $r=2$ take $p=t^2+2$, $q=t$, $l=2$. Preserve the coefficient residues of the pair modulo $l^2$, using rationals with denominators coprime to $l$. They are dense, as arbitrarily large common denominators congruent to 1 modulo $l^2$ allow a mesh $l^2/N$. Avoid the preceding proper algebraic set. Clearing denominators by a unit at $l$ preserves Eisenstein irreducibility. All $2r-2$ conjugate roots now give distinct conjugate values, proving the lemma.\ed
\pstart{10}{Attaining both degree bounds}
\tech
\par \lead{The stationary case.}Take $r\ge2$ and $r+1$ coordinates. Start with the vector of basis polynomials
\[
 f(t)=\left(2+t^2,\ 1,\ \tfrac32+t-\sum_{j=2}^r t^j,\
              \tfrac32+t^3,\ldots,\tfrac32+t^r\right)^\top ,
\]
\par where the last list is empty for $r=2$. The constant, the square and the higher powers can be recovered in turn, then the linear term. Thus $f(t)=T(1,t,\ldots,t^r)^\top$ with $T$ invertible. Its leading vector has both signs.
\par Among $t$ giving a positive ray, spread is at least $2+t^2$, with equality at zero. Near zero the first and second coordinates are the unique maximum and minimum. Perturb just these two polynomials to $p,q$ from Lemma 9.1. For all small perturbations a global minimum is still attained in this neighborhood.
\par Indeed mixed leading signs exclude all sufficiently large $|t|$ uniformly. On the remaining compact interval the second coordinate stays positive. Outside any fixed small neighborhood $p/q$ stays strictly above its value at zero by a uniform gap. Inside, the strict ordering of the extremes persists and all entries remain positive. Hence the minimizing ratio is a critical value of degree $2r-2$.
\sub{Encoding the curve by positive tables}
\par Retain $T$ for the perturbed coefficient matrix. Choose $r$ independent positive rational rows orthogonal to its last column. They exist since that rational hyperplane meets the open positive orthant. Stack them into $B$, write $BT=[C\ \ 0]$ with $C$ nonsingular, and choose a large positive integer $a$ so that
\[
 A=aB+[0\ \ C]T^{-1}>0,\qquad
 (A-(a+t)B)T=C\big([0\ \ I_r]-t[I_r\ \ 0]\big).
\]
\par This pencil has a one-dimensional kernel spanned by the perturbed $f(t)$ at every finite $t$. All positive rays are therefore accounted for. Taking $r=\min(m,n-1)$ and enlarging as in Section 4 attains $2r-2$ for $r\ge2$.
\sub{The regular case}
\par Set $k=\min(m,n)$ and $Sx=(x_2,\ldots,x_k,2x_1)^\top$. With $B=I+\one\one^\top$ and $A=BS$, the unique positive eigenray is $(1,\lambda,\ldots,\lambda^{k-1})^\top$ for $\lambda^k=2$. The spread is $\lambda^{k-1}$, which generates $\Q(\lambda)$ because $\lambda=2/\lambda^{k-1}$. Eisenstein at 2 gives degree $k$. Enlarge again and clear denominators. This completes Theorem 2.\ed

\pstart{11}{An integer example of degree four}
\base
\par Three epochs and four types already suffice to exceed the quadratic ceiling of separate fitting. Take
\[
 A=\begin{pmatrix}230&980&828&52\\414&980&874&6\\276&810&1081&35\end{pmatrix},
 \qquad
 B=\begin{pmatrix}46&460&46&46\\92&460&46&46\\46&460&92&46\end{pmatrix}.
\]
\par The kernel of $A-(4+t)B$ is spanned by
\[
 \left(\underbrace{2+t^2}_{p(t)},\
       \underbrace{1+(t+t^3)/10}_{q(t)},\
       3/2+t,\ 3/2-t-t^3\right)^\top.
\]
\par To check this, put the coefficient vectors of powers $0,1,2,3$ into the columns of $T$. Then $\det T=-23/20$, $BT=46[C\ \ 0]$ and $(A-4B)T=46[0\ \ C]$, where
\[
 C=\begin{pmatrix}15&1&1\\17&1&2\\33/2&2&1\end{pmatrix},\qquad \det C=-23/2.
\]
\par Positivity requires $-3/2<t<1$. Throughout that interval $q>0$ and
\[
 (p/q)'=-\frac{W(t)}{10q(t)^2},\qquad W(t)=t^4+5t^2-20t+2 .
\]
\par Since $W''>0$ and $W'(1)=-6$, $W$ decreases strictly. Its unique zero $\alpha$ in this interval lies in $(0.1026,0.1027)$. There the middle-sized coordinates are the third and fourth. Thus every feasible spread is at least $p/q\ge p(\alpha)/q(\alpha)$, and equality is attained at $\alpha$.
\sub{An exact certificate}
\par Eliminating $t$ from $W(t)=0$ and $p(t)-zq(t)=0$ gives, up to a nonzero constant,
\[
 g(z)=676z^4-2250z^3+1775z^2-10000z+20000 .
\]
\par Modulo 23 the degree stays four and $\gcd(g,z^{529}-z)=1$. This excludes factors of degrees one and two, hence proves irreducibility. The companion script computes both the resultant and this modular gcd.
\note{\lead{Minimum spread}$\eq=p(\alpha)/q(\alpha)\approx1.98989551$. Both intermediate weights are strictly inside the range. Restricting every weight to one of the two extremes would miss the optimum.}
\pstart{12}{An exact algorithm for a fixed number of epochs}
\tech
\par Assume rational data. For many types, enumerating all assignments to $L,U,F$ in Section 8 is expensive. A dual calculation uses only determinants of order at most $m$. Let $M(t)=A-tB$ and define
\[
 d(t)=\min_{M(t)x=0}\|\one-x\|_\infty,\qquad
 I=\left[\min_j\frac{\one^\top A_j}{\one^\top B_j},
         \max_j\frac{\one^\top A_j}{\one^\top B_j}\right].
\]
\par Any feasible $t$ is a weighted average of these column ratios. For $D=\min_{t\in I}d(t)$,
\[
 \eq=\frac{1+D}{1-D}\quad(D<1), \qquad \eq=\infty\quad(D=1).
\]
\par Indeed $x=0$ gives radius one, so minimizing jointly over $t$ and $0\le x\le2\one$ is compact. A positive ray of spread $G$ is closest to $\one$ when its extreme entries sum to 2, at distance $(G-1)/(G+1)$.
\par \lead{Dual certificate.}At fixed $t$ take any independent row basis of $M(t)$ with columns $c_j$ in $\R^r$, $r>0$. Then
\[
 d(t)=\max_{z\ne0}\frac{|\sum_j z^\top c_j|}{\sum_j |z^\top c_j|}
     =\max_J\frac{|\sum_j D_{Jj}|}{\sum_j|D_{Jj}|},\quad
 D_{Jj}=\det[\,c_{j_1}\ \cdots\ c_{j_{r-1}}\ \ c_j\,] .
\]
\par Here $J$ ranges over independent $(r-1)$-tuples, empty for $r=1$. At rank zero put $d(t)=0$. To prove the first equality, $d(t)\le u$ means that $\sum c_j$ belongs to the sum of segments $\sum_j[-u c_j,u c_j]$. Comparing all supporting linear functionals gives the ratio. For the second, maximize a linear functional and its negative on $\sum_j |z^\top c_j|\le1$. At a vertex at least $r-1$ independent forms vanish. Otherwise a nonzero perturbation can keep those zeros and the sum of absolute values fixed in both directions. The normal to those $r-1$ columns gives the displayed determinants.
\sub{One-dimensional search}
\par Split $I$ at roots of all nonzero minors of all orders. On each open interval choose one row basis. The determinant signs are fixed. Split again at numerator zeros, crossings of the resulting rational functions and zeros of their derivatives, ignoring identically zero polynomials. Evaluate the original formula at every break and endpoint, recomputing rank there, and at one interior point per final interval.
\par Each remaining piece has a monotone or constant maximum. Compact attainment makes the list sufficient even at a rank drop. For fixed $m$ the number of polynomials and comparisons is polynomial in $n$. Degrees are at most $2m$ and the procedure uses exact univariate real-root isolation. This search bound differs from the sharper degree of the answer.

\pstart{13}{What an observer can infer}
\tech
\sub{A reported date and its reference class}
\par Suppose one in fourteen people born by a given date is alive on that date. Then $1/14$ is the probability of drawing a living person uniformly from those births. Sampling an observer-year counts long lives repeatedly. A draw from a future-inclusive population needs an additional model of the future. These experiments answer different questions. None determines the probability of witnessing a technological transition without a rule specifying who counts and which dates count.
\par In the present model the epoch labels are fixed in advance. If an epoch is declared special after inspecting many events, the selection of that label is an extra source of uncertainty. Likewise, one date in one history provides no sample of an entire histogram. The model describes a comparison of predictive laws.
\sub{A million observations in the example of Section 2}
\par Give the two histories equal prior probabilities. Suppose the weights are known and equal. The laws are $P=u$ and $Q=u+\delta h_1$. With $N$ independent epoch reports, let $Z$ be the product of the $N$ likelihood ratios $Q_i/P_i$ at the reported epochs. Choosing the more likely history for each outcome and applying Cauchy--Schwarz gives
\[
 p_{\rm opt}=\tfrac12+\tfrac14\,\mathbb E_{P^{\otimes N}}|Z-1|
 \ \le\ \tfrac12+\tfrac14\sqrt{(1+6\delta^2)^N-1}.
\]
\par Indeed $\sum Q_i^2/P_i=1+6\delta^2$ and second moments multiply. At $N=10^6$, $p_{\rm opt}<0.500029$, using $(1+x)^N\le(1-Nx)^{-1}$ for $0\le Nx<1$ by the binomial theorem.
\sub{Relation to earlier work}
\par Srednicki and Hartle [1] and Azhar [2] study how assumptions about an observer's location enter predictions. Brewer, Lewis and Goodman [10] study conditioning on indexical evidence. Our question concerns one rule applied across two histories. Aronow and Lee [3] bound a population mean with uncertain sampling probabilities. Section 6 shows why optimizing one statistic at a time has different force when the weights must agree across the hypotheses.
\par Friedland [4] analyzes quotients for pairs of rectangular nonnegative operators. We ask for exact proportionality with the smallest coordinate spread. The compression argument uses a classical pencil idea [5]. The degree calculation uses parametric bases [6] and asks a structured extremal question related to algebraic optimization [7]. The age calculation invokes the classical order-two criterion [8]. Kernel avoidance for distinguishing states also appears in constrained tomography [9]. Our difference set consists only of pairs evaluated at the same profile.
\sub{From equality to magnitude}
\par In Section 4, $K$ stays fixed while $V(\one)\to0$ as $\eta\to0$. Sections 14--17 ask how much of a difference survives bounded scores. A floor of five percentage points and half of every actual gap impose different requirements.
\captn{All examples are synthetic. Priority has not been established.}
\pstart{14}{A guaranteed gap across all weights}
\tech
\par We normalize a row $\ell\in[-1,1]^m$ by reporting $|\ell^\top\Delta|/2$. This equals the absolute difference in expectations of the $[0,1]$ score $(\one+\ell)/2$. For a fixed list put
\[
 S_L(w)=\tfrac12\|L\Delta(w)\|_\infty\le V(w),\qquad
 \gamma=\min_{w\in W} V(w)>0,\quad W=[1,G]^n .
\]
\par For $0<\alpha<1$ the absolute target is $S_L\ge\alpha\gamma$ on $W$. The relative target is $S_L\ge\alpha V$ there. The latter also protects large differences. Write $a(w)=\one^\top Aw$, $b(w)=\one^\top Bw$, $t=a/b$ and $R=\max_W t/\min_W t\le G^2$ by positivity.
\par \lead{Theorem 3.}For the absolute target the following number of rows suffices, independently of both dimensions:
\[
 k=\max\left\{1,\left\lceil\frac{\log R}{4\operatorname{artanh}((1-\alpha)\gamma)}\right\rceil\right\}.
\]
\par \lead{Proof.}Divide the range of $\log t$ into $k$ equal closed intervals. In one interval let $r$ be the ratio of extreme $t$ values. Consider any convex combination $z=\sum_i p_i\Delta(w_i)$ from it. Put $x=\sum_i p_i w_i/b(w_i)$ and $T=\sum_i p_i t_i$, where $t_i=t(w_i)$. A rescaling puts $x$ in $W$ since all inequalities $x_j\le Gx_l$ are preserved. Then
\[
 P_B(x)=\sum p_i P_B(w_i),\quad P_A(x)=\sum p_i(t_i/T)P_A(w_i),
 \qquad \tfrac12\|z-\Delta(x)\|_1\le\frac{\sum p_i|t_i-T|}{2T}.
\]
\par Scale $t_i,T$ together to place $t_i$ in $[1,r]$. For $r>1$ the chord of $|t-T|$ between the endpoints bounds this last expression by
\[
 \frac{(T-1)(r-T)}{T(r-1)}\le\frac{\sqrt r-1}{\sqrt r+1}
 =\tanh((\log r)/4)\le(1-\alpha)\gamma .
\]
\par The maximum occurs at $T=\sqrt r$ and the error is zero for $r=1$. Hence $\|z\|_1\ge2\alpha\gamma$. Separate the convex hull from the open $\ell_1$ ball of this radius about zero. The separating functional normalized to $\|\ell\|_\infty=1$ has $\ell^\top z\ge2\alpha\gamma$ by duality. Take one such row per interval.\ed
\note{If $R=1$, one row retains the entire minimum by the same proof. For $G=9$, $\gamma=0.1$ and $\alpha=1/2$, even the bound $R\le81$ gives 22 rows.}
\pstart{15}{One score versus thousands}
\tech
\par \lead{Theorem 4.}Fix rational $G>1$ and positive rational $\gamma,b$ with $\gamma+b<1$. For every integer $d\ge1$ there are positive integer tables of size $(2d+2)\times 2d$ with $R=1$ and minimum $V$ equal to $\gamma$. Put $c=b(G-1)/(G+1)$. Any list satisfying the relative target with $\beta=(\alpha(\gamma+c)-\gamma)/c>0$ needs
\[
                 k\ \ge\ \tfrac12\exp(d\beta^2/2).
\]
\par \lead{Construction.}Index epochs by pairs $(i,+),(i,-)$ for $0\le i\le d$ and write $h_i=e_{i,+}-e_{i,-}$. Types are $(i,s)$ with $1\le i\le d$, $s=\pm1$. In column $(i,s)$ prescribe the difference $D_{i,s}=\gamma h_0+bs h_i$. Use the positive and negative parts of this vector for $A$ and $B$, respectively, adding $(1-\gamma-b)$ times the uniform law to both. Each column sums to one. Clear denominators jointly.
\[
 \Delta(w)=\gamma h_0+b\sum_{i=1}^d
 \frac{w_{i,+}-w_{i,-}}{\sum_{j,s}w_{j,s}}h_i .
\]
\par The first pair guarantees $\gamma$, attained at equal weights. For each sign vector $\sigma\in\{\pm1\}^d$ give weight $G$ to $(i,\sigma_i)$ and 1 to its partner. Then $\Delta=\gamma h_0+(c/d)\sum\sigma_i h_i$ and $V=\gamma+c$.
\par For one row put $u_i=\ell^\top h_i/2\in[-1,1]$. Success requires $|\sum_{i=1}^d u_i\sigma_i|\ge d\beta$. For independent fair signs the exponential moment at $\lambda>0$ is $\prod_i\cosh(\lambda u_i)\le e^{d\lambda^2/2}$ by the power series. Markov's inequality at $\lambda=\beta$ for both tails gives probability at most $2e^{-d\beta^2/2}$. The union over all rows must cover every sign vector.\ed
\note{Take $d=128$, $G=9$, $\gamma=1/10$, $b=4/5$. One event, epoch $(0,+)$, always gives a gap of $0.10$. At the sign profiles $V=0.74$. Retaining half requires $0.37$ there, so $\beta=27/64$ and at least 44,245 rows are necessary.}
\par For every fixed $0<\gamma<\alpha<1$ with rational $\gamma$, taking $b$ close to $1-\gamma$ and then $G$ sufficiently large makes $\beta>0$. Both choices are independent of $d$.
\pstart{16}{The cost of preserving a fraction}
\tech
\par Let $K_m(\alpha)$ be the minimum number of rows in $[-1,1]^m$ such that $\|Lz\|_\infty\ge\alpha\|z\|_1$ for every $z\in\Hh$. This is precisely the worst relative cost for $n\ge m-1$ ($n\ge2$) and any $G>1$ when the minimum must be positive but may depend on the tables. Indeed Section 5 with $1+\varepsilon<G$ realizes every line inside $W$ after rescaling, with positive minimum by compactness. Column splitting preserves this property. The reverse bound follows from $\Delta\in\Hh$.
\par \lead{Theorem 5.}For $0<\alpha<1$, with $H_2(p)=-p\log_2 p-(1-p)\log_2(1-p)$,
\[
 K_m(1)=2^{m-1}-1,\qquad
 \lim_{m\to\infty}\frac{\log_2 K_m(\alpha)}m
 = I(\alpha):=1-H_2\big((1-\alpha)/2\big).
\]
\par \lead{Full signal.}Use all nonconstant sign rows up to reversal. One matches the signs of any nonzero $z$, with zeros assigned freely. Conversely every nonconstant sign pattern occurs without zeros in $\Hh$ by distributing unit mass on each side with opposite signs. Equality in the triangle bound forces the row to match that pattern up to reversal.
\par \lead{Lower bound.}Let $q=2\lfloor m/2\rfloor$. Use independent fair signs on the first $q$ coordinates, zero elsewhere. Balance has probability $\binom q{q/2}2^{-q}\ge1/(q+1)$, since the central term is largest. Every balanced vector must be covered. For one row, both tails together have probability at most
\[
 2\inf_{\lambda>0} e^{-\lambda\alpha q}(\cosh\lambda)^q
 =2^{1-q I(\alpha)} .
\]
\par Here we used $|\ell_i|\le1$ in the moment calculation of Section 15. The minimizing value satisfies $\tanh\lambda=\alpha$. Thus
\[
 K_m(\alpha)\ge\max\{m-1,\ 2^{qI(\alpha)}/(2(q+1))\},
\]
where the first term follows by injectivity on $\Hh$. The upper bound follows on the next page.
\note{At $\alpha=1/2$ the exponent is approximately $0.18872$. At $m=3$ preserving equality can require two scores, while preserving the full magnitude can require three.}
\pstart{17}{A list that works in every direction}
\tech
\par \lead{Proof of Theorem 5, continued.}Fix $0<p<h<(1-\alpha)/2$ and let $\epsilon=1-2h-\alpha>0$. For any fixed $\|z\|_1=1$ draw a uniform sign row. Conditional on exactly $j=\lfloor pm\rfloor$ mismatches with the signs of $z$ (assign arbitrary signs at zero), their positions form a uniform subset. The expected sum of $|z_i|$ on that subset is $j/m\le p$. By Markov's inequality, with conditional probability at least $1-p/h$ this sum is at most $h$. Thus
\[
 \Pr\{\ell^\top z\ge \alpha+\epsilon\}\ge
 u_m=(1-p/h)\,2^{-m}\binom mj .
\]
\par Choose a maximal $\epsilon$-separated subset of the unit sphere in $\Hh$ in the $\ell_1$ norm. Balls of radius $\epsilon/2$ about its points have disjoint interiors inside the ball of radius $1+\epsilon/2$. Volume comparison in $\Hh$ bounds the size by $(1+2/\epsilon)^{m-1}$. Maximality gives an $\epsilon$-net. For
\[
 k=\left\lceil\frac{1+(m-1)\log(1+2/\epsilon)}{u_m}\right\rceil
\]
independent rows the probability of missing any net point is at most $(1+2/\epsilon)^{m-1}e^{-ku_m}<1$. Fix a successful list. Each row changes by at most $\epsilon$ in evaluation from a net point to a neighboring unit vector, proving the claim by homogeneity.
\par For $v=j/m$ the $j$th term in the binomial law with parameter $v$ is a mode by successive ratios, hence lies between $1/(m+1)$ and 1. Consequently $\log_2\binom mj=mH_2(v)+O(\log m)$ for large $m$. The upper limit is at most $1-H_2(p)$. Let $p$ increase to $(1-\alpha)/2$, choosing $h$ between them before each limit in $m$.\ed
\sub{Which guarantee is relevant?}
\par For a required absolute gap $0<\tau<\gamma$, take $\alpha=\tau/\gamma$ in Theorem 3. If the measured score gaps each have error at most $e$, the largest absolute measured gap is at least $\tau-e$. This deterministic bound gives no sample size. For the relative goal, Theorem 3 also suffices when $\alpha<\gamma$ by setting $\tau=\alpha$ since $V\le1$.
\par Random cube polytopes also arise in [11], which studies expected volume. Here support is required in every zero-sum direction. The exact tradeoff at prescribed $(G,\gamma,m,n)$ remains open.
\pstart{18}{References and reproducibility}
\fontsize{10.1}{13.1}\selectfont\setlength{\parskip}{4pt}
\newcommand{\entry}[2]{\par\begingroup\hangindent=24pt\hangafter=1\noindent\makebox[24pt][l]{\color{accent}\sffamily\bfseries[#1]}#2\par\endgroup}
\entry{1}{M. Srednicki and J. Hartle. \emph{Science in a very large universe.} Physical Review D 81, 123524 (2010). \DOI{10.1103/PhysRevD.81.123524}.}
\entry{2}{F. Azhar. \emph{Testing typicality in multiverse cosmology.} Preprint (2015). \ARX{1506.05308}.}
\entry{3}{P. M. Aronow and D. K. K. Lee. \emph{Interval estimation of population means under unknown but bounded probabilities of sample selection.} Biometrika 100, 235--240 (2013). \DOI{10.1093/biomet/ass064}.}
\entry{4}{S. Friedland. \emph{The Collatz-Wielandt quotient for pairs of nonnegative operators.} Applications of Mathematics 65, 557--597 (2020). \DOI{10.21136/AM.2020.0260-19}.}
\entry{5}{B. K{\aa}gstr\"om. \emph{Singular matrix pencils.} In Z. Bai, J. Demmel, J. Dongarra, A. Ruhe and H. van der Vorst (eds.), Templates for the Solution of Algebraic Eigenvalue Problems. SIAM (2000). \href{https://www.netlib.org/utk/people/JackDongarra/etemplates/node309.html}{\textsf{Kronecker canonical form, Netlib}}.}
\entry{6}{A. Mitsos and P. I. Barton. \emph{Parametric mixed-integer 0--1 linear programming: The general case for a single parameter.} European Journal of Operational Research 194, 663--686 (2009). \DOI{10.1016/j.ejor.2008.01.007}.}
\entry{7}{J. Nie and K. Ranestad. \emph{Algebraic degree of polynomial optimization.} Preprint (2008). \ARX{0802.1233}.}
\entry{8}{J. Pitman. \emph{Probabilistic bounds on the coefficients of polynomials with only real zeros.} Journal of Combinatorial Theory, Series A 77, 279--303 (1997), especially p.~281. \href{https://www.stat.berkeley.edu/~pitman/453.pdf}{\textsf{Author's PDF}}.}
\entry{9}{T. Heinosaari, L. Mazzarella and M. M. Wolf. \emph{Quantum tomography under prior information.} Preprint (2011). \ARX{1109.5478}.}
\entry{10}{B. J. Brewer, G. F. Lewis and J. Goodman. \emph{On the foundations of anthropic reasoning: Implications for life across the universe.} Preprint (2026). \ARX{2610.22896}.}
\entry{11}{M. Dyer, Z. F\"uredi and C. McDiarmid. \emph{Volumes spanned by random points in the hypercube.} Random Structures \& Algorithms (1992). \DOI{10.1002/rsa.3240030107}.}
\sub{Reproducing the examples}
\par Run \texttt{python3 anc/verify.py} and \texttt{python3 anc/gaps.py} with SymPy installed. Checks include 239 vertex comparisons, the quartic, the testing bound and selected instances of Sections 14--17. They do not verify the general proofs.
\sub{Research disclosure}
\par Viktor Diakin posed the epoch question and requested an extension to quantitative detection. OpenAI ChatGPT (GPT-6.3 Astra, Extra High) developed the model, arguments, text and checks. ChatGPT Dots (Nova) prepared the source for Hexagon and reran the computational checks. No independent peer review or formal verification has been performed.
\end{document}